\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154960}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={An elementary proof of the multiplicativity of Ramanujan's tau function using E8},
 pdfsubject={Eighth moments of the Gosset lattice and Ramanujan's prime recurrence}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\W}{\mathcal W}
\newcommand{\T}{\mathcal T}
\newcommand{\Iset}{\mathcal I}
\newcommand{\E}{\mathcal E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\half}{\tfrac12}
\newcommand{\tr}{\mathsf T}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\vol}{vol}
\newcommand{\lap}{\mathcal D}
\title[Ramanujan's tau function and the Gosset lattice]{An elementary proof of the multiplicativity\\ of Ramanujan's tau function using \texorpdfstring{$E_8$}{E8}}
\author[M. Davidson]{Morley Davidson}
\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\date{28 December 2026}
\hypersetup{pdfauthor={Morley Davidson}}

\makeatletter
\let\manuscriptdate\@date
\let\@date\@empty
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  {\large\scshape\authors\par}
  \vskip 4pt
  {\small\manuscriptdate\par}
  \endgroup
  \vskip 12pt}
\makeatother
\begin{document}
\begin{abstract}
We give an elementary proof of the multiplicativity of Ramanujan's
tau function, starting from the product that defines its coefficients.
Taking eight copies of Jacobi's cubic identity, we express $\tau(n)$
as twice the sum of $x_1\cdots x_8$ over vectors $x$ of squared
length $2n$ in the Gosset lattice.
Although this weight depends on the choice of axes, canceling a
single monomial in two eighth moments gives a relation between
the sums on different spheres that holds in every orthonormal basis.
Counting vectors in scaled copies of the lattice then gives the
prime recurrence, including the term $p^{11}\tau(n/p)$.
In this calculation one can replace the full lattice correspondence
by $p^4$ sublattices indexed by four field elements and one further
sublattice counted $p$ times.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}
Define Ramanujan's function $\tau$ by the expansion of the infinite product
\begin{equation}\label{product}
 \Delta(q)=q\prod_{j\ge1}(1-q^j)^{24}
   =\sum_{n\ge1}\tau(n)q^n
   =q-24q^2+252q^3-1472q^4+\cdots .
\end{equation}
Ramanujan \cite[eqs.~(92), (103)]{R} conjectured the multiplicativity
of these coefficients, and Mordell \cite{M} proved it by the theory
of modular functions.
We shall deduce the following stronger assertion from \eqref{product}
by formal power series, Euclidean geometry and counting over finite fields.

\begin{theorem}\label{main}
For every prime $p$ and every positive integer $n$ we have
\begin{equation}\label{rec}
              \tau(pn)+p^{11}\tau(n/p)=\tau(p)\tau(n),
\end{equation}
where the second term on the left is interpreted as zero when $p\nmid n$.
In particular, if $m$ and $n$ are relatively prime positive integers, then
$\tau(mn)=\tau(m)\tau(n)$.
\end{theorem}

Williams \cite[\S1]{W} raised the question of proving multiplicativity
independently of modular forms and gave elementary arguments at two
and three.
Hirschhorn \cite{H} obtained \eqref{rec} for $p=2,3,5,7,13$ by means
of Jacobi's triple product.
The general question also arises in the work of Barbero, Cerruti and
Murru \cite[Remark~2]{BCM} on convolution identities.

I had been showing Euler's pentagonal number expansion to someone
outside mathematics and explaining the multiplicativity of the coefficients in \eqref{product}.
I thought of Edward Frenkel's \emph{Love and Math} \cite{Frenkel}
and his wish to share the mysteries of mathematics.
Remembering the example of conductor eleven, I showed them his
Numberphile video on the Langlands program \cite{Numberphile}.
There the same Euler product, evaluated at $q$ and $q^{11}$,
enters a formula for counting points on a cubic modulo a prime.
As soon as we finished watching, it occurred to me to ask AI
for help in finding elementary proofs.

Our point of departure is the factorization $24=3\cdot8$ in
the exponent of \eqref{product}.
On writing each cube as a sum by Jacobi's identity, one obtains a
particularly simple weight on the Gosset lattice $L=E_8$, namely
\[
               P(x)=x_1x_2\cdots x_8 .
\]
If $L_n$ denotes the set of vectors in $L$ of squared length $2n$,
we shall prove that, for every orthogonal transformation $U$,
\begin{equation}\label{rotation}
   \sum_{x\in L_n} P(Ux)=\tau(n)\sum_{\alpha\in L_1}P(U\alpha).
\end{equation}
In the original coordinates we have $\sum_{\alpha\in L_1}P(\alpha)=1/2$,
and the identity follows directly from the product.
Why should the same proportionality hold after a change of axes?

In the eighth moment $\sum_{x\in L_n}\ip{x}{X}^8$, the coefficient
of $X_1\cdots X_8$ is precisely $8!$ times the sum that we know
in the original coordinates.
Subtracting $\tau(n)$ times the corresponding moment of $L_1$
removes this monomial, and the remaining polynomial acquires a
reflection symmetry which the lattice itself lacks.
We show in Section~\ref{axes} that the enlarged group of symmetries
makes the difference constant on every sphere, which proves
\eqref{rotation} in the new coordinates.

The freedom to choose the axes allows us to apply \eqref{rotation}
to many different copies of $\sqrt p\,L$ inside $L$.
On adding their contributions, a vector in $pL$ occurs with greater
multiplicity than any other vector on the same shell.
The excess accounts for the second summand of \eqref{rec},
and the argument works without change when $p=2$.

There is a close antecedent for both parts of the proof.
Chenevier and Lannes \cite[Ch.~V, \S4]{CL} determine the invariant
harmonic polynomial of degree eight on $E_8$ up to a scalar and
compute the eigenvalue of a lattice correspondence in terms of
$\tau(p)$.
We obtain the required normalization directly from Jacobi's identity
and evaluate the correspondence by counting graphs of alternating matrices.
The proof of Theorem~\ref{main} ends in Section~\ref{count}, with
the elementary uniqueness argument for $E_8$ given in the appendix.
Sections~\ref{small} and~\ref{compare} reduce the number of graphs
and identify the two calculations with the corresponding formulas
of Chenevier and Lannes.

\section{The sum over a shell}\label{shells}
Write $\E(q)=\prod_{j\ge1}(1-q^j)$ and let $E_r$ be the product
of the first $r$ factors, with $E_0=1$.
We first recall the finite identity that gives the required form of
Jacobi's formula.

\begin{lemma}\label{cubic}
The following identity holds in the ring of formal power series in $q^{1/8}$,
\begin{equation}\label{cube}
 q^{1/8}\E(q)^3
   =\sum_{a\in\Z}(-1)^a(a+\half)q^{(a+1/2)^2/2}.
\end{equation}
\end{lemma}
\begin{proof}
For $0\le s\le r$ put $\qbin{r}{s}=E_r/(E_sE_{r-s})$, and
assign the value zero to this expression for all other integers $s$.
Bringing the terms to a common denominator gives the recursion
\[
 \qbin{r+1}{s}=\qbin{r}{s}+q^{r+1-s}\qbin{r}{s-1},
\]
from which we obtain by induction on $r$ the finite product expansion
\[
 \prod_{j=0}^{r-1}(1+tq^j)
      =\sum_{s=0}^r t^s q^{s(s-1)/2}\qbin{r}{s}.
\]
Set $r=2N$, substitute $t=-zq^{1-N}$ and divide both sides by
$(-z)^Nq^{-N(N-1)/2}$, taking this factor on the left from the
first $N$ terms.
After the change of index $s=N+a$ we find that
\begin{equation}\label{finite}
 \prod_{j=1}^N(1-zq^j)(1-z^{-1}q^{j-1})
   =\sum_{a=-N}^N(-1)^az^a q^{a(a+1)/2}\qbin{2N}{N+a}.
\end{equation}
Apply the operator $z\,d/dz+1/2$ to both sides and then set $z=1$.
Only the derivative of $1-z^{-1}$ contributes on the left, leaving
$E_NE_{N-1}$, while the summand on the right acquires the factor
$a+1/2$.
For fixed $a$ the bracket tends coefficientwise to $\E(q)^{-1}$,
and only finitely many values of $a$ enter any given coefficient.
Multiplying the limiting identity by $q^{1/8}\E(q)$ now gives \eqref{cube}.
\end{proof}

In $\R^8$ with the usual inner product and coordinate vectors $e_i$, put
\[
 Q(x)=\tfrac12\norm{x}^2,\qquad h=(\half,\ldots,\half),\qquad
 D=\{a\in\Z^8:\textstyle\sum_i a_i\equiv0\pmod2\}.
\]
We use the following realization of the Gosset lattice and its shells,
\begin{equation}\label{lattice}
             L=D\cup(h+D),\qquad L_n=\{x\in L:Q(x)=n\}.
\end{equation}
Since $2h\in D$, the set $L$ is a lattice, and the two index
relations $[L:D]=[\Z^8:D]=2$ show that a fundamental parallelepiped
of $L$ has volume one.
The congruence $a_i^2\equiv a_i\bmod2$ gives $Q(D)\subseteq\Z$, and
$Q(h+a)=1+\frac12\sum_i a_i+Q(a)$ gives the same conclusion on $h+D$.
Polarization shows in turn that the inner products of lattice vectors
are integers.

\begin{proposition}\label{shellprop}
For every positive integer $n$, the coefficient of $q^n$ in
\eqref{product} is given in the coordinates of \eqref{lattice} by
\begin{equation}\label{shell}
                   \tau(n)=2\sum_{x\in L_n}P(x).
\end{equation}
\end{proposition}
\begin{proof}
On raising \eqref{cube} to the eighth power we obtain, for $x=h+a$
with $a\in\Z^8$, the term $(-1)^{\sum_i a_i}P(x)q^{Q(x)}$.
Negating the first coordinate of $x$ replaces $a_1$ by $-a_1-1$,
reversing both the sign of $P$ and the parity of $\sum_i a_i$.
Thus the two parity classes contribute equally, and the even one
gives the sum over $h+D$ with positive sign in front of $P$.
On each shell of $D$ the sum vanishes by the same coordinate
reflection, so we may adjoin $D$ to obtain \eqref{shell}.
\end{proof}

The eighth power of Jacobi's identity also occurs in the partition
formula of Goran-Dumitru and Merca \cite[Theorem~4.1]{GM}.
Here the advantage of incorporating $D$ is that reflection in the
hyperplane perpendicular to $h$ preserves the resulting lattice.
The first shell of $L$ consists of the following $240$ vectors,
called roots,
\[
 \pm e_i\pm e_j\quad(i<j),\qquad
 (\pm\half,\ldots,\pm\half)\quad\text{with an even number of minus signs}.
\]
The $112$ integral roots contribute zero to \eqref{shell}, while
the remaining $128$ give $\sum_{\alpha\in L_1}P(\alpha)=128/2^8=1/2$.

\section{The effect of a change of axes}\label{axes}
Although negating a single coordinate takes $h$ out of $L$, negating
any two coordinates preserves both cosets in \eqref{lattice}.
The distinction between these two operations is essential in the argument
that follows.

\begin{lemma}\label{radial}
Suppose that a polynomial in eight real variables is invariant under
each coordinate sign change and under the reflection
\[
                        s_h X=X-\ip{X}{h}h .
\]
Then the polynomial is constant on every sphere centered at the origin.
\end{lemma}
\begin{proof}
The product of $s_h$ with the first coordinate sign change fixes
the orthogonal complement of $\Pi=\operatorname{span}(e_1,h)$
pointwise and acts on $\Pi$ as a rotation.
Its angle $\theta$ is twice the angle between the normals up to sign, so
\[
              2\cos\theta=4\ip{e_1}{h}^2/\norm h^2-2=-3/2 .
\]
Doubling the angle replaces $2\cos\theta$ by $(2\cos\theta)^2-2$,
which squares the denominator when the fraction is in lowest terms.
Indeed the numerator $a^2-2b^2$ is relatively prime to $b$ whenever
$a$ and $b$ are relatively prime.
Since the successive denominators are unbounded, the rotation must
have infinite order.

On a circle in $\Pi$ centered at zero, translated by a vector in
$\Pi^\perp$, the polynomial restricts to a trigonometric polynomial
in the angle $t$.
If the radius is positive, this restriction takes one value at
infinitely many distinct points of the circle.
Subtracting that value and multiplying by a suitable power of $e^{it}$
gives a polynomial in $e^{it}$ with infinitely many zeros.
Hence the original polynomial is invariant under every rotation in $\Pi$.

On any nonempty level set of our polynomial on a fixed sphere,
choose a point $X$ maximizing $X_1$, as we may by compactness.
By changing signs we may take all its coordinates to be nonnegative.
If any coordinate other than the first is positive, the projection
onto $\Pi$ has length
\[
           \left(X_1^2+\frac{(X_2+\cdots+X_8)^2}{7}\right)^{1/2}>X_1 .
\]
Rotating this projection onto the positive first axis contradicts
the choice of $X$.
Every nonempty level set therefore contains the same point of the
sphere, proving the assertion.
\end{proof}

To apply this lemma to the shells of $L$, we return to the homogeneous
polynomial of degree eight defined by
\begin{equation}\label{moment}
                    F_n(X)=\sum_{x\in L_n}\ip{x}{X}^8 .
\end{equation}
We can now recover the mixed coefficient of $F_n$ in any orthonormal basis.

\begin{proposition}\label{momentprop}
For each positive integer $n$ there exists a real number $c_n$ such that
\begin{equation}\label{radialdiff}
              F_n(X)-\tau(n)F_1(X)=c_n\norm X^8 .
\end{equation}
In particular, the shell sums satisfy \eqref{rotation} for every orthogonal $U$.
\end{proposition}
\begin{proof}
Invariance under the simultaneous negation of any two coordinates
implies that all the exponents of a monomial occurring in $F_n$
have the same parity.
In degree eight the only monomial with all exponents odd is
$X_1\cdots X_8$, whose coefficient by \eqref{shell} is
\[
                  8!\sum_{x\in L_n}P(x)=\frac{8!}{2}\tau(n).
\]
Since $\tau(1)=1$, the difference on the left of \eqref{radialdiff}
has only even exponents and so admits the individual changes of sign.
Both moments are also invariant under $s_h$, because $\ip{x}{h}$
is integral for $x\in L$ and $s_h$ is an involution preserving lengths.
By Lemma~\ref{radial} the difference is constant on the unit sphere,
and homogeneity of degree eight gives \eqref{radialdiff} on all of $\R^8$.

We may now replace $X$ by $U^\tr X$ in \eqref{radialdiff} and
compare the coefficients of the monomial $X_1\cdots X_8$.
The radial term still has zero mixed coefficient, whereas
$\ip{x}{U^\tr X}=\ip{Ux}{X}$ gives \eqref{rotation} on the left.
\end{proof}

For a sublattice $M$ of $L$ we shall use the notation
\[
 S_M(t)=\sum_{\substack{x\in M\\Q(x)=t}}P(x),\qquad
 S(t)=S_L(t)=\tfrac12\tau(t),
\]
with all three functions set equal to zero at nonintegral arguments.
If $M=\sqrt p\,UL$ with $U$ orthogonal, the substitution
$x=\sqrt p\,Uy$ multiplies $Q$ by $p$ and gives $P(x)=p^4P(Uy)$.
Applying \eqref{rotation} yields the identity we need for each such copy,
\begin{equation}\label{scaled}
                         S_M(pn)=\tau(n)S_M(p).
\end{equation}
It will be useful that this identity involves no division by a shell sum.

\section{Sublattices obtained by reduction modulo a prime}\label{lift}
Let $V=L/pL$ and write $\overline Q$ for the form obtained by reducing
$Q$ modulo $p$.
The result is independent of the representative of a class, since
$Q(x+py)=Q(x)+p\ip{x}{y}+p^2Q(y)$ for $x,y\in L$.
Its polar form $B(x,y)=\overline Q(x+y)-\overline Q(x)-\overline Q(y)$
is the reduction of the inner product, which has Gram determinant one
in any lattice basis and hence remains nonsingular upon reduction
even in characteristic two.
We call a vector singular if $\overline Q$ vanishes on it, and a
subspace totally singular if all its vectors are singular.

\begin{lemma}\label{split}
For every prime $p$ there are coordinates on $V$ in which
\begin{equation}\label{hyper}
             V=\F_p^4\oplus\F_p^4,\qquad \overline Q(u,v)=u\cdot v .
\end{equation}
\end{lemma}
\begin{proof}
We first exhibit four independent vectors spanning a totally singular
subspace, distinguishing the odd primes from the prime two.
For odd $p$ the eight vectors $e_{2j-1}\pm e_{2j}$ with $1\le j\le4$
form a basis modulo $p$, since their Gram matrix is $2I_8$.
In this basis the form $\overline Q$ is the sum of eight squares,
so it suffices to construct two perpendicular singular vectors in
each block of four coordinates.
The sets of values of $a^2$ and $-1-b^2$ in $\F_p$ each have
$(p+1)/2$ elements, so there are $a,b$ with $a^2+b^2=-1$.
We can therefore take $(1,0,a,b)$ and $(0,1,-b,a)$ in each block.

For $p=2$ we use the following vectors in the original Euclidean coordinates,
\[
 (1,1,1,1,0,0,0,0),\quad(1,1,0,0,1,1,0,0),\quad
 (1,0,1,0,1,0,1,0),\quad 2e_1 .
\]
Each has $Q=2$, and their mutual inner products are even.
An integral combination lying in $2L$ must have all entries even,
since the eighth entry is zero and the coordinates of any vector of
$2L$ have the same parity.
Positions $4,6,7$ show that the first three coefficients are even,
and the last must be even as well since $e_1\notin L$.

In either case, denoting the four classes by $a_i$, choose $b_j$ with
$B(a_i,b_j)=\delta_{ij}$ by nonsingularity.
Pairing with the $a_i$ shows that the eight vectors are independent.
In the resulting basis the quadratic form has the expression
\[
 \overline Q\bigg(\sum_i u_i a_i+\sum_j v_j b_j\bigg)
              =u\cdot v+v^\tr C v ,
\]
where we take $C$ upper triangular by placing the coefficient of each
$v_i v_j$ in position $(i,j)$ for $i\le j$.
The change of coordinates $u'=u+Cv$ proves \eqref{hyper} without any
division by two.
\end{proof}

For a totally singular subspace $W$ of dimension four, let
\begin{equation}\label{inverse}
                   M_W=\{x\in L:x\bmod pL\in W\}.
\end{equation}
This sublattice has index $p^4$ in $L$ and hence covolume $p^4$,
and $p$ divides $Q(x)$ for every $x\in M_W$.
Consequently $p^{-1/2}M_W$ has covolume one and $Q$ takes integer
values on it.
By Proposition~\ref{unique} in the appendix, there is an orthogonal
transformation $U_W$ such that
\[
                         M_W=\sqrt p\,U_W L .
\]
Thus \eqref{scaled} applies to the inverse image of every totally
singular four-dimensional subspace.

\section{Counting the occurrences of a vector}\label{count}
We first count the nonzero singular vectors in the coordinates
of \eqref{hyper}, obtaining $(p^4-1)(1+p^3)$ in all.
Indeed there are $p^4-1$ with $u=0$, and each nonzero $u$ admits
$p^3$ values of $v$ perpendicular to it.
A multiset of totally singular four-dimensional subspaces covering
each nonzero singular vector $c$ times must therefore have $c(1+p^3)$
members, since each member contains $p^4-1$ nonzero vectors.
As the zero vector belongs to every member, its multiplicity
exceeds the common multiplicity of the other singular vectors by $cp^3$.

Write $\Alt_4(\F_p)$ for the space of matrices $T$ with $T^\tr=-T$
and zero diagonal, imposing the latter condition explicitly at two.
The identity $u\cdot Tu=0$ shows that the following spaces are totally singular,
\[
 W_T=\{(u,Tu):u\in\F_p^4\},\qquad
 W_\infty=\{(0,v):v\in\F_p^4\}.
\]
Let $\W$ contain the $p^6$ graphs $W_T$ once each and the vertical
space $W_\infty$ with multiplicity $p^3$.

\begin{lemma}\label{graphs}
Every nonzero singular vector belongs to exactly $p^3$ members of $\W$,
counted with their multiplicities.
\end{lemma}
\begin{proof}
When $u=0$ and $v\ne0$, the only members containing the vector
are the $p^3$ copies of the vertical space.
For the remaining vectors we may permute the coordinates in both
blocks so as to have $u_1\ne0$.
In solving $Tu=v$, choose freely the three entries above the diagonal
of the lower $3\times3$ block.
The last three rows determine $T_{21},T_{31},T_{41}$ uniquely, and
the first row then holds because $u\cdot(Tu-v)=0$.
The three free entries give exactly the stated multiplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We sum the weight $P(x)$ over all pairs $(W,x)$ for which $W\in\W$,
$x\in M_W$ and $Q(x)=pn$.
Since each vector in $L_{pn}$ has singular reduction, it occurs
$p^3$ times in the sum, with an additional $p^6$ occurrences
precisely when $x\in pL$.
To evaluate the extra contribution we write $x=py$, obtaining
$Q(y)=n/p$ and $P(x)=p^8P(y)$.
Counting first by $x$ and then dividing by $p^3$ yields
\begin{equation}\label{double}
   \frac1{p^3}\sum_{W\in\W}S_{M_W}(pn)=S(pn)+p^{11}S(n/p).
\end{equation}
Thus three of the eleven powers of $p$ come from the excess
multiplicity and the other eight from the degree of the weight.

If instead we fix $W$ and sum first over its lattice vectors,
\eqref{scaled} makes the left side of \eqref{double} equal to
$\tau(n)$ times its value at $n=1$.
That value is $S(p)$ by \eqref{double}, so multiplication by two
and the identification \eqref{shell} prove the recurrence for every $n$.

Finally, if $p\nmid b$, the sequences $\tau(p^r b)$ and
$\tau(p^r)\tau(b)$ agree at $r=0,1$ and both satisfy
\[
              a_{r+1}=\tau(p)a_r-p^{11}a_{r-1}\qquad(r\ge1).
\]
They therefore agree for every nonnegative integer $r$, and
removing the prime powers of $m$ successively proves multiplicativity
whenever $\gcd(m,b)=1$.
\end{proof}

An example at two illustrates why we kept \eqref{scaled} in its
undivided form.
Let $B_0$ act on each successive pair of coordinates by
$(a,b)\mapsto(a+b,a-b)$.
For $x\in L$ its outputs are integers with even sum
$2(x_1+x_3+x_5+x_7)$, and $B_0^2=2I$ gives $2L\subseteq B_0L\subseteq L$.
Since $Q(B_0x)=2Q(x)$ and $|\det B_0|=16$, the image modulo $2L$
is a totally singular four-dimensional subspace.
Every integral root has a zero pair, and each pair of a half-integral
root produces a zero coordinate.
It follows that $S_{B_0L}(2)=0$, although the sublattice satisfies
all the conditions used in the count.

\section{A family with four parameters}\label{small}
There is considerable freedom in the choice of subspaces used in
\eqref{double}.
In fact we can partition $\W$ into $p^2$ multisets, each of which
gives the same formula after a change of normalization.

\begin{proposition}\label{four}
There exists a four-dimensional linear subspace $\T$ of $\Alt_4(\F_p)$
such that, for every nonzero $u\in\F_p^4$,
\begin{equation}\label{evaluation}
                \{Tu:T\in\T\}=u^\perp .
\end{equation}
The graphs belonging to any coset of $\T$, together with $p$ copies
of $W_\infty$, cover every nonzero singular vector exactly $p$ times.
Among linear spaces of alternating matrices with property
\eqref{evaluation}, four is the least possible dimension.
\end{proposition}
\begin{proof}
Let $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
and choose a $2\times2$ matrix $C$ with no eigenvalue in $\F_p$.
For odd $p$ take $C=\left(\begin{smallmatrix}0&\delta\\1&0\end{smallmatrix}\right)$
with $\delta$ a nonsquare, and at two take
$C=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
Every nonzero member of $\mathcal B=\{cI+dC:c,d\in\F_p\}$ is invertible,
so evaluation $B\mapsto By$ is a bijection from $\mathcal B$ to $\F_p^2$
for each $y\ne0$.
Since transposition preserves invertibility, the same assertion
holds for the map $B\mapsto B^\tr y$.

Consider the four-dimensional space of alternating matrices given by
\[
 \T=\left\{\begin{pmatrix}aJ&B\\-B^\tr&bJ\end{pmatrix}
             :a,b\in\F_p,\ B\in\mathcal B\right\}.
\]
To count the solutions of $Tu=v$ in this space, write $u=(x,y)$
and $v=(r,s)$ in blocks of length two, with $x\cdot r+y\cdot s=0$.
If both $x$ and $y$ are nonzero, the equation $x^\tr By=x\cdot r$
leaves exactly $p$ choices of $B$ by the bijection just proved.
For each choice the equations
\[
                   aJx=r-By,\qquad bJy=s+B^\tr x
\]
determine $a$ and $b$ uniquely, since the two right sides are perpendicular
to $x$ and $y$, respectively.
If $x=0$ and $y\ne0$, then $By=r$ determines $B$ and $bJy=s$
determines $b$, leaving $a$ free.
When $y=0$ and $x\ne0$, the equations $-B^\tr x=s$ and $aJx=r$
likewise leave $b$ free.
For a coset $T_0+\T$ the same count applies with $v$ replaced by
$v-T_0u$, and the vertical copies account for $u=0$.

It remains to exclude dimension three, the dimension of the image
in \eqref{evaluation}.
In that case evaluation at every nonzero $u$ would be injective,
so every nonzero matrix in the space would be invertible.
Expanding the determinant of an alternating matrix gives
\[
           \det T=(T_{12}T_{34}-T_{13}T_{24}+T_{14}T_{23})^2 .
\]
In linear coordinates on a three-dimensional space the expression
being squared is a homogeneous quadratic $g$ in three variables.
By Fermat's little theorem its number $Z$ of zeros satisfies
\[
           Z\equiv\sum_{z\in\F_p^3}\big(1-g(z)^{p-1}\big)
                 \equiv0\pmod p .
\]
For the last congruence, each monomial has some exponent $j<p-1$
because its total degree is at most $2(p-1)$.
The sum of $t^j$ over $\F_p$ vanishes in the field, immediately
for $j=0$ and otherwise by scaling with $\lambda$ such that
$\lambda^j\ne1$, which exists by the root bound.
The origin cannot be the sole zero, proving the required contradiction.
\end{proof}

Property \eqref{evaluation} fails exactly when there are independent
vectors $u,w$ for which $w^\tr Tu=0$ for every matrix in the space.
Equivalently, the alternating forms have a common totally isotropic
plane.
The minimal dimension in Proposition~\ref{four} is consequently the
case $s_4(\F_p)=4$ of Gow and Quinlan \cite[Corollary~8]{GQ}.
The construction above makes the decomposition of \eqref{double}
explicit, since we can allocate $p$ of the $p^3$ vertical copies
to each of the $p^2$ cosets.

\section{The lattice correspondence of Chenevier and Lannes}\label{compare}
We compare the polynomial and the count separately, using the numbering
of the French preprint of Chenevier and Lannes \cite{CL}.

\subsection{The harmonic polynomial}
For a polynomial in the variables $X_i$ let $\lap=\sum_i\partial^2/\partial X_i^2$
be the Laplacian, and call the polynomial harmonic if $\lap$ annihilates it.
In the notation of \eqref{moment} the polynomial in
\cite[Ch.~V, Proposition~4.3]{CL} is
\[
                         A(X)=F_1(X)-30\norm X^8 .
\]
The full moment formula obtained from Proposition~\ref{momentprop} is
\begin{equation}\label{octic}
             F_n(X)=\frac{|L_n|n^4}{8}\norm X^8+\tau(n)A(X).
\end{equation}
To determine the radial term we use the elementary differentiation
formulas $\lap^4\ip{x}{X}^8=8!\norm x^8$ and
$\lap\norm X^j=j(j+6)\norm X^{j-2}$ for positive even $j$.
Applying $\lap^4$ to both sides of \eqref{radialdiff} therefore
gives the missing constant
\[
 c_n=\frac{8!\,2^4}{(2\cdot8)(4\cdot10)(6\cdot12)(8\cdot14)}
              \big(|L_n|n^4-240\tau(n)\big)
     =\frac{|L_n|n^4}{8}-30\tau(n).
\]

The same reflection argument explains why $A$ spans the invariant
harmonic polynomials of degree eight.
The sixth moment of $L_1$ has only even exponents, since a monomial
of degree six cannot have eight odd exponents.
Lemma~\ref{radial} makes it radial, and evaluation at $e_1$ gives
$28+128/2^6=30$.
As each root has squared length two, we obtain
$\lap F_1=8\cdot7\cdot2\cdot30\norm X^6=\lap(30\norm X^8)$, as
required for harmonicity of $A$.
Given any homogeneous harmonic polynomial of degree eight invariant
under the orthogonal group $G$ of $L$, subtract a multiple of $A$
to cancel its mixed coefficient, using $[X_1\cdots X_8]A=8!/2$.
The remainder is radial by Lemma~\ref{radial}, and harmonicity
forces the multiple of $\norm X^8$ to vanish.

The group $G$ is finite because it permutes the spanning set $L_1$,
and its action on that set is transitive.
Indeed permutations and even sign changes suffice within each type
of root, and $s_h$ carries $e_1+e_2$ to $e_1+e_2-h$.
At $\alpha=e_1+e_2$ the two roots $\pm\alpha$ contribute $2\cdot2^8$
to $F_1(\alpha)$, and another $48$ integral and $64$ half-integral
roots have inner product $\pm1$ with $\alpha$.
By transitivity, the value of $A$ at every root is therefore
$624-30\cdot16=144$.
Since orthogonal substitutions commute with $\lap$ and $P$ is
harmonic, its average under $G$ is a multiple of $A$.
Summing over the roots and then over an arbitrary shell gives
\begin{equation}\label{avg}
 \frac1{|G|}\sum_{g\in G}P(gX)=\frac{A(X)}{2\cdot240\cdot144},
 \qquad \sum_{x\in L}A(x)q^{Q(x)}=240\cdot144\,\Delta(q).
\end{equation}
This recovers the normalization of \cite[Ch.~V, Proposition~4.3]{CL}
from the mixed coefficient of the product.
The same averaging applies to any harmonic weight of degree eight,
as in the study of spherical cubature formulas \cite{HPV}.

\subsection{The full family of sublattices}
Let $\Iset$ consist of all totally singular four-dimensional subspaces
of $V$ and let $\W_0$ be one of the multisets in Proposition~\ref{four}.
For a finitely supported function $f:L\to\C$ put
$B_f(W)=\sum_{x\in M_W} f(x)$ and write
$\ell_{2r}(p)=\prod_{i=0}^{r-1}(1+p^i)$.

\begin{proposition}\label{full}
For every such function the following three normalized sums agree,
\begin{align}
 \frac1p\sum_{W\in\W_0}B_f(W)
    &=\frac1{p^3}\sum_{W\in\W}B_f(W)
     =\frac1{\ell_6(p)}\sum_{W\in\Iset}B_f(W) \notag\\
    &=\sum_{\substack{x\in L\\p\mid Q(x)}} f(x)
                          +p^3\sum_{x\in pL}f(x).\label{all}
\end{align}
\end{proposition}
\begin{proof}
For the first two sums the assertion follows from the multiplicities
in Lemma~\ref{graphs} and Proposition~\ref{four}.
In $\F_p^r\oplus\F_p^r$ with form $u\cdot v$, denote by $N_r$ the
number of totally singular subspaces of dimension $r$.
There are $(p^r-1)(1+p^{r-1})$ nonzero singular vectors, by the count
at the start of Section~\ref{count}.

Each of these vectors can be carried to $(e_1,0)$ by an isometry
of the quadratic space.
To see this, interchange the blocks if necessary and use
$(u,v)\mapsto(gu,g^{-\tr}v)$ with $gu=e_1$.
The new $v$ has first entry zero, so it is the first column of an
alternating matrix $T$.
Applying the isometry $(u,v)\mapsto(u,v-Tu)$ now takes the vector
to the required representative.
The perpendicular space of a singular line modulo the line is
therefore the split space in dimension $2r-2$, as one sees by
deleting the first coordinate in each block for the line through $(e_1,0)$.
Passage to this quotient and inverse image give exactly $N_{r-1}$
maximal singular spaces through the chosen line.
Counting incidences with nonzero vectors gives the recursion
\[
        N_r(p^r-1)=(p^r-1)(1+p^{r-1})N_{r-1},\qquad N_0=1 .
\]
Thus $N_r=\ell_{2r}(p)$, and at $r=4$ the multiplicities of a nonzero
singular vector and of zero are $\ell_6(p)$ and $(1+p^3)\ell_6(p)$,
respectively.
\end{proof}

The inverse images for $W\in\Iset$ are the lattices called
\emph{perestroïkas} in \cite[Ch.~IV, Proposition~2.10]{CL}.
Taking $f$ equal to $P$ on $L_{pn}$ and zero elsewhere in
\eqref{all} gives the coefficient calculation for their operator
$K_p$ in \cite[Ch.~V, Lemma~4.9]{CL},
\[
 \sum_{W\in\Iset}\ \sum_{\substack{x\in M_W\\Q(x)=pn}}P(x/\sqrt p)
      =p^{-4}\ell_6(p)\big(S(pn)+p^{11}S(n/p)\big).
\]
The factor $p^{-4}$ comes from evaluating the weight after rescaling
the lattice.
By \eqref{rec} the multiplier of $S(n)$ is
$p^{-4}\ell_6(p)\tau(p)=2p^{-4}(p^4-1)\tau(p)/(p-1)$, precisely
the eigenvalue in \cite[Ch.~V, Corollary~4.10]{CL}.
Chenevier and Lannes describe their lemma as a harmonic variant of
Eichler's commutation relation \cite[Satz~21.3]{E}.
Formula \eqref{all} shows why $p^4$ graphs and one repeated vertical
space suffice for this calculation, even when $p\mid n$.
The equality concerns sums of a common function over vectors, and
imposes no corresponding equality for arbitrary functions of the sublattices.

\appendix
\section{Uniqueness of the lattice in dimension eight}\label{uniqueapp}
For completeness we give the geometric argument used in
Section~\ref{lift}.
Griess \cite{Gr} gives another elementary treatment of the uniqueness
theorem in the course of classifying unimodular lattices of small rank.

\begin{proposition}\label{unique}
If $K$ is a lattice of covolume one in $\R^8$ on which
$Q(x)=\norm x^2/2$ takes integral values, there is an orthogonal
transformation $U$ with $K=UL$.
\end{proposition}
\begin{proof}
By a lattice we mean the integer span of a linearly independent
set of vectors in Euclidean space.
For a lattice $M$ write $\vol M$ for the volume of a basis
parallelepiped in its span and $\det M=(\vol M)^2$ for its Gram
determinant.
We recall the elementary facts about indices which we shall need.
Every subgroup of $\Z^d$ has a basis, as one sees by projecting
onto the first coordinate and using induction on $d$ for the kernel.
If the image is nonzero, adjoining a lift of its positive generator
to a basis of the kernel gives the desired basis.
For a subgroup $M'$ of finite index in $M$ we have
$\vol M'=[M:M']\vol M$, since translates of a fundamental cell of
$M$ by representatives of $M/M'$ form a fundamental region for $M'$.
Two bounded fundamental regions have the same volume by cutting one
along translates of the other and translating the pieces back.

The dual lattice $M^*$ in the span of $M$ consists of the vectors
which pair integrally with $M$.
If the Gram matrix in a basis is $G_0$, the dual has coordinate
lattice $G_0^{-1}\Z^d$ in that basis.
For integral $G_0$ this gives $M\subseteq M^*$ and
$[M^*:M]=\det M$ by the volume formula, since $\det G_0$
clears the denominators of $G_0^{-1}$.
In particular, polarization and the covolume hypothesis give $K=K^*$.

Suppose that $k<8$ mutually perpendicular roots $r_i$ have been
chosen in $K$, starting with the empty set.
Write $A_0=\sum_{i=1}^k\Z r_i$ for their integer span and
$M=K\cap A_0^\perp$ for the perpendicular lattice, and put $d=8-k$.
Since the orthogonal projection of $2x$ onto the span of $A_0$
is $\sum_i\ip{x}{r_i}r_i$ for $x\in K$, we obtain
\[
                 2K\subseteq A_0\oplus M\subseteq K,
                     \qquad \operatorname{rank}M=d .
\]
The map $x\mapsto(\ip{x}{r_i}\bmod2)_i$ has kernel $A_0\oplus M$,
because the projection of $x$ belongs to $A_0$ exactly when the
pairings are even.
Taking indices and using orthogonality thus gives
\[
                2^k\det M=[K:A_0\oplus M]^2\le 2^{2k}.
\]
On dualizing the first inclusion we find that
$A_0^*\oplus M^*\subseteq\half K$, whence $2M^*\subseteq M$ by
perpendicularity to $A_0$.
Combining the resulting inequality $\det M=[M^*:M]\le[M^*:2M^*]=2^d$
with our first determinant bound gives
\begin{equation}\label{volume}
                       \vol M\le 2^{\min(d,8-d)/2}.
\end{equation}

The open unit ball in dimension $d$ has volume $V_d$ strictly
greater than the right side of \eqref{volume} throughout this range.
Indeed $V_1=2$, $V_2=\pi$, and integration in the first two
coordinates gives
\[
 V_d=2\pi V_{d-2}\int_0^1 r(1-r^2)^{(d-2)/2}\,dr
                 =\frac{2\pi}d V_{d-2}\qquad(d\ge3).
\]
Substitution for $3\le d\le8$ gives the successive values
\[
 \frac{4\pi}3,\quad\frac{\pi^2}2,\quad\frac{8\pi^2}{15},\quad
 \frac{\pi^3}6,\quad\frac{16\pi^3}{105},\quad\frac{\pi^4}{24},
\]
for which even the bound $\pi>3$ suffices.
Cut the ball along translates of a half-open fundamental cell of $M$
and translate the pieces into that cell.
Since the sum of their volumes exceeds the volume of the cell, two
distinct points of the ball differ by a vector in $M$.
Its squared length is positive, even and less than four, so the
difference supplies the next root.
Continuing in this way gives eight mutually perpendicular roots in $K$.

With all eight roots chosen, $A_0\subseteq K\subseteq A_0^*=\half A_0$,
so $K$ is the full inverse image of a binary subspace
\[
 C=\left\{c\bmod2:c\in\Z^8,\ \half\sum_i c_i r_i\in K\right\}
           \subseteq\F_2^8 .
\]
The index $[K:A_0]=2^4$ shows that $C$ has dimension four.
For two vectors represented by $c$ and $b$ the quadratic form on
the first and their mutual inner product are, respectively,
\[
                         \tfrac14\sum_i c_i^2,\qquad
                         \tfrac12\sum_i c_i b_i .
\]
Thus the number of ones in every word is divisible by four, and
$C\subseteq C^\perp$ for the ordinary binary dot product.
Equality follows by dimension, and the all-ones word belongs to $C$
because it is perpendicular to every word of even weight.

Take the all-ones word as the first row of a basis matrix of $C$.
If two columns were equal, the word supported on just those
positions would belong to $C^\perp=C$, in contradiction to the
divisibility of its weight by four.
The last three entries of the eight columns therefore run through
$\F_2^3$ exactly once, determining the matrix up to permutation of
the columns.
Applying the construction also to $L$ and identifying the two
orthogonal frames in the corresponding order proves the proposition.
\end{proof}

\section*{Acknowledgment}
The author used OpenAI's ChatGPT to develop the argument, search the
literature, check the calculations, and prepare the manuscript.

\end{document}